\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A zero of high multiplicity for polynomials with unimodular coefficients},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Multiplicity at one]{A zero of high multiplicity for polynomials with unimodular coefficients}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\newcommand{\T}{\mathbb T}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\ov}{\overline}

\begin{document}

\begin{abstract}
For every $N\ge 32m^2$ there is a polynomial $\sum_{j=0}^{N-1}y_jX^j$
divisible by $(X-1)^m$ with $|y_j|=1$ and $|y_j-i^j|\le 1/3$ for every $j$.
Together with the known upper bound, this gives square-root growth in
Erd\'elyi's Problem 2.4 (Problem 3 in the published chapter). We prove a joint endpoint and difference estimate
on a discrete polynomial space. It makes a rational correction of the
sequence $i^j$ contractive. The proof also gives a regular family and a
construction with algebraic coefficients. We give a short independent
upper estimate to state the full order result proved in Lean.
\end{abstract}
\maketitle

\section{The coefficient condition}

Let $M(N)$ be the maximum order of vanishing at $1$ among the polynomials
\[
 F(X)=\sum_{j=0}^{N-1}y_j X^j,\qquad |y_j|=1\quad(0\le j<N).
\]
Throughout, $N\ge1$ counts coefficients, so the degree is $N-1$.
The maximum exists since the possible orders form a nonempty subset
of $\{0,\ldots,N-1\}$.

In his survey \cite[Problem 2.4 in the manuscript, Problem 3 in print]{E},
Erd\'elyi asks how many zeros at $1$
a polynomial in this class can have, counted with multiplicity.
He raises the possibility of logarithmic growth.
An upper bound of order $\sqrt N$ is known even when the coefficients
other than the constant may have arbitrary modulus at most one.
See Borwein, Erd\'elyi and K\'os \cite[Theorem 2.4]{BEK} and
Krasikov \cite[Theorem 3, (14)]{K}.
The real construction of \cite[Theorem 2.5]{BEK} reaches the square-root
scale with the moduli below one except at one end.
The issue is whether every coordinate can simultaneously have modulus one.

\begin{theorem}\label{main}
For integers $m\ge0$ and $N\ge1$ satisfying $32m^2\le N$, there exist
coefficients of modulus one such that
\[
 (X-1)^m\mid F(X),\qquad |y_j-i^j|\le \tfrac13\quad(0\le j<N).
\]
In particular
\[
 \left\lfloor\sqrt{N/32}\right\rfloor \le M(N)
 < 2\sqrt{(N-1/2)\log 2}.
\]
\end{theorem}

The upper inequality follows from Krasikov's factorial estimate \cite{K}
and the strict logarithm comparison in Section~\ref{upper}.
Section~\ref{upper} gives both a derivation and a shorter bound
$M(N)^2<6N$. The new content is the lower construction at \emph{every} length.
The coefficients range over the complex circle. The distinct questions
for signs and the ternary alphabet in \cite[Problems 2.2--2.3]{E}
remain outside this argument. Our focus is the effective lower bound at every length,
including the coordinate constraint and its formal verification.
We make no claim about an optimal leading constant.

Let $V_m\subset\CC^N$ consist of the samples of all complex polynomials
of degree less than $m$ at $0,1,\ldots,N-1$. Write $P$ for the orthogonal
projection onto $V_m$, with the counting norm and the inner product
conjugate linear in its first variable.
Testing against $\binom jk$ for $0\le k<m$ gives the equivalence
\begin{equation}\label{moments}
 (X-1)^m\mid F \quad\Longleftrightarrow\quad Py=0.
\end{equation}

For $m\ge1$ and odd $N$, the first-order polynomial drift conditions
of Su, Bruinsma and Campbell \cite[Eqs.~(20), (22), (36)]{SBC}
include precisely these moment equations, with
$y_j=\exp(i\phi'_{j+1})$ and drift degree $m-1$.
Their triangular change of phases has diagonal entries $\pm1$ and
preserves a common shift of all phases. Such a shift preserves the zero
moments and, since $N$ is odd, can impose the alternating phase sum in
their gate equation. Thus the minimum odd length for these first-order
conditions has order $m^2$.

The projection is real. We begin at $z_j=i^j$. A good starting point needs
both a small error $Pz$ and a well-conditioned differential of $y\mapsto Py$
on the product of circles. Squaring $z_j$ gives $(-1)^j$.
This turns the second requirement into a bound on alternating sums.

\section{A discrete energy estimate}

We use $\Delta p_j=p_{j+1}-p_j$ on $0\le j<N-1$.
The next estimate treats the two endpoints and the differences together.
\begin{lemma}\label{energy}
For $p\in V_m$,
\begin{align}
 N\big(|p_0|^2+|p_{N-1}|^2+\norm{\Delta p}^2\big)&\le 2m^2\norm{p}^2,
 \label{joint}\\
 \norm{p}_\infty&\le \sqrt{2/N}\,m\norm p.\label{max}
\end{align}
\end{lemma}
\begin{proof}
Set
\begin{align*}
 Bp_j &= j(p_j-p_{j-1}), &
 Cp_j &=(j-N+1)(p_{j+1}-p_j),\\
 E_R(p)&=N|p_{N-1}|^2+\sum_{j=1}^{N-1}j|p_j-p_{j-1}|^2,\\
 E_L(p)&=N|p_0|^2+\sum_{j=0}^{N-2}(N-1-j)|p_{j+1}-p_j|^2 .
\end{align*}
A zero prefactor removes any out-of-range term. Expanding gives
\[
 E_R(p)=\norm p^2+2\Re\ip p{Bp},\qquad
 E_L(p)=\norm p^2+2\Re\ip p{Cp}.
\]
Both $B$ and $C$ act as multiplication by $k$ modulo $V_k$ on $V_{k+1}$,
as seen from the leading coefficient of a monomial.
Thus on $V_{k+1}\ominus V_k$ both energies equal $(2k+1)\norm p^2$.
Write $p=\sum_{k<m}p^{(k)}$ in these orthogonal increments, allowing
zero increments. For either energy $E$ we have
\[
 \sqrt{E(p)}\le \sum_{k<m}\sqrt{2k+1}\,\norm{p^{(k)}}
 \le \left(\sum_{k<m}(2k+1)\right)^{1/2}\norm p =m\norm p.
\]
The first inequality uses the triangle inequality for a weighted Euclidean
norm of linear data. Adding both estimates after squaring proves \eqref{joint}.
Each endpoint alone has modulus at most $m\norm p/\sqrt N$.
For any $j$, apply this endpoint bound to the longer of $[0,j]$ and
$[j,N-1]$ on the integer grid. It contains at least $N/2$ points,
and translation preserves the degree bound. This proves \eqref{max}.
\end{proof}

\section{Two cancellations}

Assume $32m^2\le N$. Write $D=\diag((-1)^j)$ and recall $z_j=i^j$.
\begin{lemma}\label{cancel}
One has $\norm{Pz}\le 13/50$ and $\norm{PDP}_{\rm op}\le 1/4$.
\end{lemma}
\begin{proof}
For $W_N(p,u)=\sum_{j<N}u^jp_j$ we have
\begin{equation}\label{parts}
 (1-u)W_N(p,u)=p_0-u^Np_{N-1}+uW_{N-1}(\Delta p,u).
\end{equation}
Let $a=13/50$. We show $|W_N(p,i)|\le a\norm p$ on $V_m$ by induction
on $m$, with trivial base case $V_0=0$. Since $N-1\ge32(m-1)^2$ for $m\ge1$,
the last term is bounded by $a\norm{\Delta p}$. Hence
\[
 2|W_N(p,i)|^2\le (2+a^2)
  (|p_0|^2+|p_{N-1}|^2+\norm{\Delta p}^2)
 \le \frac{2+a^2}{16}\norm p^2\le2a^2\norm p^2.
\]
Use $\ov p$ in place of $p$ and take a supremum.

For $p,q\in V_m$, apply \eqref{parts} with $u=-1$ to $\ov p_j q_j$.
The product difference has the two terms
$\ov{\Delta p_j}q_{j+1}$ and $\ov{p_j}\Delta q_j$. Grouping them with
opposite endpoints gives
\begin{align*}
 2|\ip p{Dq}|
 &\le |p_0q_0|+\sum_{j<N-1}|\Delta p_j|\,|q_{j+1}|
   +|p_{N-1}q_{N-1}|+\sum_{j<N-1}|p_j|\,|\Delta q_j|\\
 &\le (|p_0|^2+\norm{\Delta p}^2)^{1/2}\norm q
   +\norm p(|q_{N-1}|^2+\norm{\Delta q}^2)^{1/2}
 \le \tfrac12\norm p\norm q .
\end{align*}
Here \eqref{joint} was used twice. Restricting both vectors to the range of
$P$ yields the compression bound.
\end{proof}

\section{An exact correction on the circle}\label{correct}

For $w\in V_m$ put
\[
 t_j=\Im(\ov{z_j}w_j),\qquad
 y_j(w)=z_j\frac{1+it_j}{1-it_j}.
\]
These coefficients have modulus one. The identity $2iz_j t_j=w_j-z_j^2\ov{w_j}$
gives
\[
 y(w)=z+w-D\ov w+R(w),\qquad R_j(w)=\frac{-2z_jt_j^2}{1-it_j}.
\]
For real $t,s$,
\[
 \left|\frac{t^2}{1-it}-\frac{s^2}{1-is}\right|
 =|t-s|\left|\frac{t}{1-it}+\frac{s}{(1-it)(1-is)}\right|
 \le |t-s|(|t|+|s|).
\]
Thus $\norm{R(w)}\le2\norm{w}_\infty\norm w$ and
\[
 \norm{R(w)-R(v)}\le 2(\norm{w}_\infty+\norm{v}_\infty)\norm{w-v}.
\]
Define the real map $T(w)=w-Py(w)=-Pz+PD\ov w-PR(w)$ on $V_m$.
On the closed ball $\norm w\le2/3$, inequality \eqref{max} gives
$\norm{w}_\infty\le1/6$. Since $\ov w\in V_m$, Lemma~\ref{cancel} gives
\begin{equation}\label{numerical}
 \norm{T(w)}\le \frac{13}{50}+\frac16+\frac29=\frac{146}{225}<\frac23,
 \qquad \operatorname{Lip}(T)\le\frac14+\frac23=\frac{11}{12}.
\end{equation}
The fixed point $w_*$ satisfies $Py(w_*)=0$ and lies in the interior.
Moreover $|y_j(w_*)-z_j|\le2|t_j|<1/3$. This proves the construction
in Theorem~\ref{main} by \eqref{moments}.

\begin{corollary}\label{regular}
One can take algebraic coefficients. Near this solution the coefficient
vectors satisfying \eqref{moments} in the product of circles form a smooth
manifold of real dimension $N-2m$. For $m\ge1$, within this manifold almost every
sufficiently close vector has multiplicity exactly $m$ at $1$ and no
other unit-circle zero.
\end{corollary}
\begin{proof}
The projector $P$ is rational by the Gram formula using the monomial vectors.
The unique fixed point in the given ball is defined by polynomial equalities
and inequalities over $\mathbb Q$ in real coordinates, after clearing the
positive denominators. By quantifier elimination for real closed fields each
coordinate is algebraic. At $w_*$ the real differential of $w\mapsto Py(w)$
is invertible by \eqref{numerical}. Factoring it through the tangent space of
the torus proves surjectivity there. The regular level set theorem gives the
local manifold of dimension $b=N-2m$.

Assume $m\ge1$. For $\beta\in\T\setminus\{1\}$ adjoin the equation
$F(\beta)=0$. At $\beta=1$ adjoin $\sum_j j^m y_j=0$ instead.
The augmented coefficient rows in either case are independent.
Their span consists of sequences $p(j)+c\beta^j$, $\deg p<m$, in the
first case, and polynomials of degree at most $m$ in the second.
Indeed taking $m$ differences distinguishes the last row.
Any nonzero vector of this span has at least
$L=\lfloor N/(m+1)\rfloor>4m+2$ nonzero coordinates. It satisfies a
recurrence with characteristic polynomial $(X-1)^m(X-\beta)$ and so
cannot vanish at $m+1$ consecutive indices.

At a failure of real surjectivity of the augmented differential in the phases,
a nonzero vector $a$ in the row span satisfies $a_jy_j\in\RR$ for every
$j$. This follows by applying a real functional to the columns multiplied
by $iy_j$. Normalize its complex row coefficients to a unit vector.
The parameter count is at most one for $\beta$ and $2m+1$ for that vector.
On any chosen $L$ nonzero coordinates the phases are then fixed up to signs.
The remaining $N-L$ phases are free. Such failures lie in countably many
smooth images of dimension at most $N-L+2m+2<b$, using charts where the
chosen entries do not vanish and treating $\beta=1$ separately.
These images are $b$-null by local Lipschitz continuity.

On the surjective locus the augmented zero sets, with $\beta$ varying
off $1$ or fixed at $1$, have respective dimensions $b-1$ and $b-2$.
Their projections to the torus are again $b$-null. These two arguments
handle the whole circle at once.
\end{proof}

\begin{remark}
The two existence clauses have different proofs. The distinguished algebraic
fixed point can have unwanted zeros. For example, at $m=1$ and $4\mid N$
the vector $z$ itself solves the moment equation. Also, even the zero-sum
condition at odd length rules out using Gaussian rational coefficients.
A rational point on the circle can be written $(a+ib)/c$ with $c$ odd
and $a+b$ odd, by reducing the Pythagorean equation. Clearing denominators
in the sum leaves the parity obstruction.
\end{remark}

\begin{proposition}\label{algo}
At zero target the fixed point construction admits deterministic approximation in polynomial
bit time in $N$ and the requested precision in bits. For every $h\in V_m$
of norm at most $1/100$ it also produces a solution of $Py=h$ with
the same coefficient restrictions, taking the target as additional input
to the iteration.
\end{proposition}
\begin{proof}
For the second statement use $T+h$. The margin $2/3-146/225=4/225$
in \eqref{numerical} suffices. For approximation at $h=0$, start from zero,
round the output of each step to a dyadic vector with Euclidean error at
most $\eta\le 1/100$, then project back by $P$. The error after $k$ steps
in the input to $y$ is at most
\[
 \tfrac23(11/12)^k+12\eta.
\]
The coordinate map to $y$ is $2$-Lipschitz since $t\mapsto (1+it)/(1-it)$
has derivative of modulus at most two on the real line. Thus $O(b+1)$
steps and dyadic precision $b+O(1+\log N)$ suffice for error $2^{-b}$.
With the monomial basis, the entries of the Gram matrix and of its inverse
have polynomial bit size by the determinant bound. Use rational elimination
to form the projector. Every step starts with a projected dyadic vector.
One application of the coordinate fractions, matrix multiplication and
rounding uses only polynomially many bits, even taking products of all
the denominators in one sum. This controls the intermediate sizes without
an assumption on growth in the unrounded iteration.
\end{proof}

\section{Two upper tests}\label{upper}

Suppose $F$ has order $m\ge1$ at $1$, and set $k=\lceil m/2\rceil$.
Any real polynomial $g$ of degree below $k$ gives by \eqref{moments}
\begin{equation}\label{test}
 g(0)^2\le\sum_{j=1}^{N-1}g(j)^2,
\end{equation}
since $2k-2<m$.

\subsection{A short Fej\'er test}
Let $G_0=0$, $G_1=1$ and
$G_{l+2}(x)=2+2xG_{l+1}(x)-G_l(x)$.
Then $\deg G_k\le k-1$ and $G_k(1)=k^2$.
The polynomials $H_l=1-(1-x)G_l$ satisfy the Chebyshev recurrence and
\[
 (H_{l+1}-xH_l)^2+(1-x^2)H_l^2=1-x^2
\]
by induction, starting from $H_0=1$, $H_1=x$.
Thus $|H_l|\le1$ on $(-1,1)$.
For $g(j)=G_k(1-2j/N)$ we get $0\le g(j)\le N/j$ at $1\le j<N$.
Using \eqref{test} and $1/j^2\le 1/(j-1)-1/j$ for $j\ge2$ gives
\[
 k^4\le N^2\sum_{1\le j<N}j^{-2}<2N^2,\qquad
 m^2\le4k^2<4\sqrt{2}\,N<6N .
\]

\subsection{The classical endpoint test}
For completeness we recover the sharper bound of
\cite[Theorem 3, (14)]{K}.
Let $u$ be the projection of the first coordinate vector onto $V_k$,
so $u$ is real and $u_0=\norm u^2=L$. Apply \eqref{test} to $u$ to get
$L^2\le L-L^2$, hence $L\le1/2$. We compute $L$ directly.

For $0\le l<k$ put
$B_l(t)=\binom{t}{l}\binom{t-N}{l}$ and $q_l=\Delta^l B_l$.
Expanding the difference, using the zeros of $B_l$ on
$0,\ldots,l-1$ and $N,\ldots,N+l-1$, gives
\[
 \sum_{j=0}^{N-1} q_l(j)p(j)
 =(-1)^l\sum_{j=l}^{N-1} B_l(j)\nabla^l p(j),
 \qquad \nabla p(j)=p(j)-p(j-1).
\]
The $q_l$ are orthogonal with leading coefficients $(2l)!/(l!)^3$.
Substituting $p=q_l$ gives
\[
 \norm{q_l}^2=\binom{2l}l\sum_{j=l}^{N-1}\binom jl\binom{N+l-j-1}l
 =\binom{2l}l\binom{N+l}{2l+1}.
\]
The sum counts sets of $2l+1$ elements by their median.
Since $q_l(0)=(-1)^l\binom{N-1}l$, the sum for $L$ telescopes,
\[
 L=\sum_{l<k}\frac{q_l(0)^2}{\norm{q_l}^2}
   =\sum_{l<k}(T_l-T_{l+1})=1-T_k,\qquad
 T_l=\prod_{j=1}^l\frac{N-j}{N+j-1}.
\]
Consequently $T_k\ge1/2$. Taking logarithms and applying
$\log((1-t)/(1+t))<-2t$ for $t=(j-1/2)/(N-1/2)$ gives
$-\log 2\le\log T_k<-k^2/(N-1/2)$.
This proves the stated upper inequality, also trivial at order zero.

\section{Verification and scope}
A companion Lean 4.33.1 project with Mathlib proves
\texttt{PhaseOne.multiplicity\_at\_one} for actual polynomials of degree
$d=N-1$, including divisibility, the lower multiplicity and the coordinate
bounds. It expresses polynomial sequences by vanishing forward differences.
The upper theorem uses the Fej\'er test. The combined statement
\texttt{PhaseOne.optimal\_order} proves attainment and
\[
 M(N)^2<6N,\qquad N<32(M(N)+1)^2,\qquad
 N\ge32\ \Longrightarrow\ N<128M(N)^2 .
\]
Both the construction and the upper estimate include all positive lengths
in their indicated ranges. The formal proofs end at these claims.
The sharper classical bound, Corollary~\ref{regular},
Proposition~\ref{algo} and the application to first-order drift
conditions rely on the written arguments.

\paragraph{Disclosure.}
OpenAI Codex contributed extensively to the mathematical arguments,
formalization, checking and writing. This preprint is primarily
AI-generated and has not undergone human review.


\begin{thebibliography}{9}
\raggedright
\bibitem{BEK}
P. Borwein, T. Erd\'elyi and G. K\'os,
\href{https://people.tamu.edu/~terdelyi/papers-online/PLMS.pdf}{Littlewood-type
problems on $[0,1]$}, Proc. London Math. Soc. (3) \textbf{79} (1999), 22--46.
\bibitem{E}
T. Erd\'elyi,
\href{https://people.tamu.edu/~terdelyi/papers-online/ATAI.pdf}{On the multiplicity
of the zeros of polynomials with constrained coefficients},
author manuscript dated November 29, 2019, pp.~5--7.
\href{https://doi.org/10.1007/978-3-030-60622-0_9}{Published chapter},
\emph{Approximation Theory and Analytic Inequalities}, pp.~165--177,
Problem~3 on p.~170.
\bibitem{K}
I. Krasikov, Multiplicity of zeros and discrete orthogonal polynomials,
Results Math. \textbf{45} (2004), 59--66, preprint \arx{math/0204317}.
\bibitem{SBC}
Q. D. Su, R. Bruinsma and W. C. Campbell,
Quantum gates robust to secular amplitude drifts, Phys. Rev. A
\textbf{104} (2021), 052625, \arx{2108.04726}.
\end{thebibliography}
\end{document}